\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Maximizing the number of plexes in a Latin square},pdfauthor={Emma Vine},
  pdfsubject={Latin squares and asymptotic enumeration},
  pdfkeywords={Latin square, plex, duplex, transversal, finite group, permanent}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}

\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}

\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\A}{\mathcal A}

\newcommand{\ab}{\mathrm{ab}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\leanabstract}{The theorems and the formula for the sum of powers have been verified in Lean 4.}
\newcommand{\leansection}{%
\section*{Formal verification}

The accompanying development uses Lean 4.36.0 and Mathlib 4.36.0.
The statements in \texttt{Challenge.lean} and the proofs imported by
\texttt{Solution.lean} use the namespace \texttt{PlexExtrema}.
The objects counted are sets of $rn$ cells with all degrees at most
$r$, which forces equality. The index is fixed before the error
tolerance and the order threshold.

\begingroup\emergencystretch=2em
For \cref{thm:maximum} see
\texttt{maximum\_all\_orders} and \texttt{admissible\_maximizers}.
The latter and \texttt{even\_admissible} give \cref{thm:duplex} at
$r=2$. The results on stability and the cost of edits are
\texttt{half\_stability}, \texttt{stability\_iff},
\texttt{edit\_cost} and \texttt{strict\_loss}.
The two parts of \cref{thm:group} are
\texttt{group\_obstruction} and \texttt{group\_estimate}.
In \texttt{binary\_approximation} the estimate~\eqref{eq:turn} holds
to any fixed accuracy for sufficiently small $4s/n$ and large $n$.
The bound~\eqref{eq:budget} and \cref{thm:rare} are
\texttt{weighted\_bound} and \texttt{rare\_duplexes}.\par\endgroup

In \texttt{power\_formula} the functions have Euclidean norm one
and are multiplied by $\sqrt n$ in the product of coordinates.
The result controls the real part for every choice of representatives.
The formal proof identifies the classes on copies at a sufficiently
small cutoff by separation and projection to the flat array. It
also works for polystochastic arrays supported on the blocks and
dominating $T_0/2$. For the extraction it treats a small or negative
real part by an upper bound and uses a relative estimate for the
remaining case. For groups it uses uniform errors tending to zero
per character. The identity that the sum is real, the cutoff $3/4$
for the special perturbations and the sharper intermediate errors
in \cref{sec:groups} are outside the formal claims.
}

\begin{document}
\title{Maximizing the number of plexes in a Latin square}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 1, 2027}
\begin{abstract}
Which Latin squares have the most duplexes? We prove that, for all
sufficiently large orders, every maximizer is an abelian group table
up to independent permutations of the rows, columns and symbols.
The same conclusion holds for every fixed positive even degree $r$
in place of two. For fixed odd $r$ it holds at odd orders and at multiples
of four, with a condition on the sum of the elements of the group.
At orders twice an odd number the maximum for odd $r$ is asymptotic
to half the usual upper bound. We characterize the squares attaining
the full bound asymptotically by their distance in cells from
admissible tables. For fixed odd $r$ we obtain a relative asymptotic for group tables
satisfying the sum condition in the abelianization. We also bound
the number of duplexes in a construction of Luria.
\leanabstract
\end{abstract}
\maketitle
\section{Introduction}

A duplex in a Latin square is a set of cells meeting every row,
column and symbol twice. The addition tables of all large abelian
groups are asymptotically extremal for the number of duplexes
\cite[Theorem~1.1]{Plexes}. Could a different Latin square improve
on every such table, even by one duplex?

\begin{theorem}\label[theorem]{thm:duplex}
For all sufficiently large $n$, every Latin square of order $n$
with the maximum number of duplexes is an abelian group table
up to independent relabellings of its three parts.
\end{theorem}

Thus, for instance, at sufficiently large prime orders the cyclic
square is the unique maximizer up to these relabellings. When there
are several abelian groups of order $n$, the exact comparison between
them remains open. At the other end of the range the conjecture
of Rodney, recorded by Wanless~\cite{Wanless,Survey}, asks whether
every square of order at least two has a duplex. In \cref{sec:rare}
we use Luria's construction~\cite{Luria} of squares with few
transversals to give large squares with a positive but exponentially
small number of duplexes relative to the natural counting scale.

\subsection{The maximum at fixed degree}
Fix a positive integer $r$. An \emph{$r$-plex} is a set of cells
using every row, column and symbol exactly $r$ times. We count each
set once, with no ordering of its cells. Write $K_r(L)$ for the count
in a square $L$ of order $n$ and $M_r(n)=\max_L K_r(L)$. Put
\begin{equation}\label{eq:scale}
 N=rn,\qquad A_r(n)=\frac{(N!)^2}{n^N(r!)^{3n}},\qquad
 c_r=\exp\left(-\frac{1+(r-1)^3}{2r}\right),\qquad
 D_r(n)=n c_r A_r(n).
\end{equation}
All errors are uniform in the indicated squares and groups as
$n\to\infty$ with $r$ fixed.

Call a square $P$ \emph{admissible} for $r$ if there is an abelian
group $G$ and bijections $a,b,c$ from the three parts to $G$ with
\begin{equation}\label{eq:admissible}
 c(P(i,j))=a(i)+b(j),\qquad r\sum_{g\in G}g=0.
\end{equation}
The second condition is necessary for an $r$-plex of this table,
by summation. The sum of the elements of a finite abelian group is
killed by two, by pairing each element with its inverse. Hence for
even $r$ every abelian table qualifies. For odd $r$ the sum must
vanish. Let $d(L,P)$ be the number of cells where $L$ and $P$ differ.

\newpage
\begin{theorem}\label[theorem]{thm:maximum}
For every fixed $r\ge1$,
\[
 \frac{M_r(n)}{D_r(n)}=
 \begin{cases}
  1/2+o(1)& r\text{ odd and } n\equiv2\pmod4,\\
  1+o(1)&\text{otherwise}.
 \end{cases}
\]
In the second case, for all sufficiently large $n$, every maximizer
is admissible for $r$.
\end{theorem}

\begin{theorem}\label[theorem]{thm:stability}
Fix $r\ge1$.
\begin{enumerate}
\item[(a)] For each $\delta>0$ there is $C=C(r,\delta)$ such that,
for all sufficiently large $n$, every $L$ with
$K_r(L)\ge(1/2+\delta)D_r(n)$ satisfies $d(L,P)\le Cn$ for some
admissible $P$.
\item[(b)] Along any sequence of Latin squares of orders tending to
infinity, $K_r(L)/D_r(n)\to1$ if and only if, from some point on,
there are admissible squares $P$ with $d(L,P)=o(n)$.
\end{enumerate}
\end{theorem}

The scale in part~(b) is linear in the order, although a square has
$n^2$ cells. We prove a uniform estimate for the loss close to $P$.
For admissible $P$, $d=d(L,P)$ and $n$ sufficiently large,
\begin{equation}\label{eq:cost}
 K_r(L)=K_r(P)\left(1-r\frac dn
                 +O_r\left(\frac{d^2}{n^2}\right)\right).
\end{equation}
In particular the loss is strict when $0<d\le\eta_r n$ for a small
constant $\eta_r>0$. This is where asymptotic stability gives an
exact conclusion about the maximizers.

\subsection{Multiplication tables}
Let $G$ now be any finite group of order $n$, let $L_G$ be its
multiplication table and write $\bar g$ for the image of $g$ in
the abelianization $G^{\ab}$, written additively. Put
$q=|G^{\ab}|$ and $s_G=\sum_{g\in G}\bar g$. The sum includes each
coset with its multiplicity.

\begin{theorem}\label[theorem]{thm:group}
If $rs_G\ne0$, then $K_r(L_G)=0$. If $rs_G=0$, then
\[
 K_r(L_G)=(1+o(1))\,q c_r A_r(n).
\]
The relative error is uniform, including for bounded $q$.
\end{theorem}

\subsection{Earlier results}
Kline~\cite[Theorems~1 and~14]{Kline} determines the maximum and the
admissible group counts on the logarithmic scale, also for varying
indices. For three rows, normalize each column of a simple difference
matrix by a common right translation to $(a,b,1)$. The row, column
and symbol $ab^{-1},b,a$ form a cell of $L_G$. Distinct normalized
columns give distinct cells, and the prescribed quotient counts
are precisely the plex conditions. In particular Kline's result
already gives existence under $rs_G=0$ at large order.

For $r=1$, \cref{thm:maximum,thm:stability} are the transversal
results of~\cite[Theorems~1.1--1.3]{Maximum}. The group asymptotic
then follows from Eberhard, Manners and Mrazovi\'c~\cite{EMM}.
For even $r$ the relative estimate in \cref{thm:group} and the value
of the maximum to relative error $o(1)$ were proved
in~\cite[Theorems~1.1 and~1.2]{Plexes}. We recover the upper bound
from that work for every fixed $r$. Our questions concern the
identity of the exact maximizers, the distance of a near maximizer
from a table, and the exceptional branch for odd $r\ge3$.
The odd-degree extension of the group asymptotic uses the same
character calculation as the even case.

\subsection{The proof}
Replace each row, column and symbol by $r$ copies. A perfect
matching of the resulting triples projects to a multiset of
cells. To count sets we use the perturbations that detect repeated
cells in~\cite{Plexes}. Every high stationary direction on the copies
is constant on each fibre after normalization. The contribution
of a direction on the original square is consequently raised to
the $r$th power. This gives an additive formula that remains useful
when the terms cancel.

Close to the upper bound, almost every direction has modulus close
to one, and the reconstruction in~\cite{Maximum} applies directly.
Above one half, the phases matter. At degree one the stationary
sum has a local description as the probability of one value of
a sum of independent variables. At degree $r$ one obtains the
$r$-fold convolution. An atom of mass greater than one half
forces the same most likely value in every copy of each factor.
The factor $r$ survives in the resulting balance equation. This
recovers precisely the condition in~\eqref{eq:admissible}.

\section{A sum of powers}\label{sec:formula}

Give each of the $n^2$ triples $(x,y,L(x,y))$ probability $1/n^2$.
The three letters are pairwise independent and uniform. We also use
such laws on three parts of a common size $m$. Let
\[
  \Lambda(u)=\E u_1(x)u_2(y)u_3(z),\qquad
  \ip fg=\E\ov f g .
\]
Each of the three functions in a unit triple $u$ has $L^2$ norm one
in the uniform probability measure. By Cauchy--Schwarz,
$|\Lambda(u)|\le1$. Write $u_v$ for the value at a letter $v$ and
$e$ for the random triple. We call $u$ \emph{stationary} of value
$\lambda>0$ if
\begin{equation}\label{eq:stationary}
 \E\left[\prod_{w\in e\setminus\{v\}}u_w\,\middle|\,v\in e\right]
       =\lambda\ov{u_v}\qquad\text{for every letter }v .
\end{equation}
Then $\Lambda(u)=\lambda$. Identify triples that differ by three
constant phases of product one. On the resulting classes put
\[
  Z(u)=\prod_v\ov{u_v},\qquad W(u)=\lambda^m Z(u).
\]
The product defining $Z$ is over all $3m$ letters. In particular
$|W(u)|\le\lambda^m$ by the arithmetic-geometric mean inequality.

Let $\A_\eps(L)$ contain one representative of every stationary class
of the square with $\lambda\ge1-\eps$.

\begin{proposition}\label[proposition]{prop:powers}
For fixed $r\ge1$ and any sufficiently small fixed $\eps>0$,
uniformly over Latin squares of order $n$,
\begin{equation}\label{eq:powers}
  \frac{K_r(L)}{D_r(n)}
      = S_r(L)+o(1),\qquad
  S_r(L)=\frac1n\operatorname{Re}\sum_{u\in\A_\eps(L)}W(u)^r .
\end{equation}
\end{proposition}

The error is additive. In particular we allow cancellation throughout
the proof. Conjugation permutes the classes and conjugates the weights,
so their sum of powers is real.

\subsection{The permanent input}

An array $T$ of order $m$ with nonnegative entries and all line
sums one gives a law as above by assigning probability $T(e)/m^2$
to each triple. Its permanent $P(T)$ is the sum of products of
weights over sets of $m$ triples using every letter once. Write
\[
 B_m=\frac{(m!)^2}{m^m},\qquad
 \kappa(T)=m^{-2}\sum_e T(e)^2 .
\]
We use the following parts of~\cite[Proposition~2.1]{Permanents}.
One can choose a family $\mathcal F$ of at most $2m$ stationary
triples, of value at least $3/4$, with distinct members of absolute
inner product at most $1/4$ in each part, such that
\begin{equation}\label{eq:array}
 \frac{P(T)}{m B_m}=
 \frac{e^{-\kappa(T)/2}}m\operatorname{Re}
       \sum_{v\in\mathcal F}\lambda(v)^m Z(v)+o(1)
\end{equation}
uniformly in $T$. For fixed $J$, every triple of functions of modulus
one with $m(1-|\Lambda|)\le J$ is within $O(\sqrt{J/m})$ in each part,
up to constant phases, of a member with $m(1-\lambda)\le J$.

We also use the geometry of~\cite[Lemma~2.2]{Maximum}, valid for every
law with uniform independent pairs. In each part of a stationary
triple of value at least $1-\eps$,
\begin{equation}\label{eq:moduli}
 |u_v|\le 1/\lambda,\qquad
 \sum_{v\text{ in the part}}\big||u_v|^2-1\big|\le 8m(1-\lambda).
\end{equation}
Distinct classes have absolute inner products at most $12\eps$ in
each part, and there are at most $(1+16\eps)m$ such classes.

\subsection{The copies}

Replace each letter by $r$ copies. A block consists of the $r^3$
triples above one cell of $L$. As in~\cite[Section~3]{Plexes}, choose
three pivots $a,b,c\in[r]$ in each block. With $v_a(i)=1-r\ind_{\{i=a\}}$,
give the block the entries
\[
 T_t(x_i,y_j,z_\ell)=
 \frac{1+t v_a(i)v_b(j)v_c(\ell)}r,\qquad |t|<1/(2r^3),
\]
and give every triple outside the blocks weight zero.
The pivots can vary between blocks. The identities
$\sum_i v_a(i)=0$ and $\sum_i v_a(i)^2=r(r-1)$ give unit line sums and
\begin{equation}\label{eq:collision}
 \kappa(T_t)=1/r+2\alpha t^2,\qquad \alpha=(r-1)^3/(2r).
\end{equation}

Average each function on its fibres and write $u_i=\bar u_i+u_i^\perp$
for the orthogonal decomposition so obtained. The form of $T_t$ on
$u$ is the form of $L$ on the three averages plus the perturbation
on the three perpendicular parts. Indeed every mixed term vanishes
on summing in the copy indices. The perturbation is bounded in
absolute value by
\[
 \theta\prod_i\norm{u_i^\perp}_2,\qquad
 \theta=|t|(r-1)^3<1/2,
\]
by entrywise domination by $\theta T_0$ and Cauchy--Schwarz.
If $s=\max_i\norm{u_i^\perp}_2>0$, test~\eqref{eq:stationary} in a
part attaining this maximum against $u_i^\perp$. This gives
$\lambda s^2\le\theta s^3$. Since $s\le1$, we conclude that every
stationary triple of value at least $3/4$ is constant on the fibres.
Conversely, pulling back a stationary triple of $L$ preserves the
equations and the value. The new weight is exactly
$\lambda^{rn}Z(u)^r=W(u)^r$.

\subsection{Which directions occur}

We claim that, uniformly in the square, the pivots and $t$,
\begin{equation}\label{eq:pivots}
 \frac{P(T_t)}{n B_N}=e^{-1/(2r)-\alpha t^2}S_r(L)+o(1).
\end{equation}
The covering assertion in~\eqref{eq:array} is important here.
A separated family need not be specified by a fixed cutoff.

Fix $J>0$. Consider a lifted stationary triple with $N(1-\lambda)\le J$.
Replace each entry by its phase, using $1$ at zero, to obtain $f$.
By~\eqref{eq:moduli} the mean absolute change in each part is
$O(J/N)$. Since all entries are bounded, telescoping the three
factors gives $N(1-|\Lambda(f)|)=O(J)$. The mean squared change is
also $O(J/N)$. Apply the covering assertion of~\cite[Proposition~2.1(3)]{Permanents}
with threshold $CJ$ for a sufficiently large absolute constant $C$.
It gives a member of $\mathcal F$ of value at least $1-CJ/N$ at distance $O(\sqrt{J/N})$ from the lift in
each part, up to phases. Its absolute inner products with the lift
tend to one. The separation of distinct stationary classes forces
equality of classes. Conversely every member with $N(1-\lambda)\le J$
comes from $\A_\eps(L)$ for large $n$. The omitted terms on either
side, after division by $n$, have total modulus $O_r(e^{-J})$ by
the size bounds. Apply~\eqref{eq:array} with $m=N$, let $n$ tend to
infinity and then let $J$ tend to infinity. This proves~\eqref{eq:pivots}.

\subsection{Removing repetitions}

We detail the extraction from~\cite[Proposition~3.1]{Plexes} because
its leading factor now depends on $L$ and may tend to zero.
Choose the pivots independently and uniformly in each block and
independently between blocks. Let $D$ run over the diagonals on
the copies, that is, the sets of $N$ supported triples using each
letter once. Write $m_e(D)$ for the number projecting onto the cell
$e$. For $m$ triples in one block the $m$ copy indices in each part
are distinct. On any $j$ of them the mean of the product of the
$j$ pivot values $v_a$ is $1-j$, since the pivot hits one of the
indices with probability $j/r$. Thus, with a weight $w>0$ independent
of $D$,
\begin{align}
 H_n(t)&=\frac{\E P(T_t)}{n B_N}
   = w\sum_D\prod_e p_{m_e(D)}(t),\qquad w=\frac1{n r^N B_N},
       \label{eq:extract}\\
 p_m(t)&=\sum_{j=0}^m\binom mj(1-j)^3t^j .\notag
\end{align}
For $0<t<1/(2r^3)$ we have $0<p_m(t)\le1$ by the entrywise
positivity within the blocks and the signs of the coefficients.
In particular $p_0=p_1=1$, $p_2=1-t^2$. No factor decreases on
replacing $t$ by $-t$. For $m\ge3$ the cubic term alone gives
$p_m(-t)-p_m(t)\ge16t^3\ge16t^3p_m(t)$.

Along any sequence of squares, pass to a subsequence on which the
bounded numbers $S_r(L)$ tend to $s$. By~\eqref{eq:pivots},
$H_n(t)\to s\exp(-1/(2r)-\alpha t^2)$, so $s\ge0$. At each fixed
positive $t$ as above the contribution in~\eqref{eq:extract} of
diagonals using a block at least three times is at most
$(H_n(-t)-H_n(t))/(16t^3)=o(1)$. Put
\[
 F_n(z)=w\sum_{D:\,\max_e m_e(D)\le2}z^{|\{e:m_e(D)=2\}|}.
\]
It follows that $F_n(1-t^2)\to s\exp(-1/(2r)-\alpha t^2)$.
The coefficients are nonnegative and sum to at most $H_n(0)=O(1)$.
A diagonal subsequence argument gives coefficientwise convergence
on a further subsequence, hence convergence on compact subsets of
$|z|<1$ by a geometric tail bound. The identity theorem forces
the limit to be $s\exp(-1/(2r)-\alpha(1-z))$. Every subsequence
therefore gives the same limit $s c_r$ at zero whenever $S_r(L)\to s$.

To project injectively, choose, for every letter, a bijection from
its $r$ occurrences in the plex to the $r$ copies. These $3n$
choices are independent. Hence
\[
 F_n(0)=w(r!)^{3n}K_r(L)=\frac{K_r(L)}{nA_r(n)} .
\]
This proves~\cref{prop:powers}, since a sequence violating uniformity
would still have a subsequence on which $S_r(L)$ converges.

\begin{remark}\label{rmk:factor}
The extraction also works with a different positive normalizer $b$
in place of $n$ if $\E P(T_t)/(bB_N)$ has a bounded leading factor
independent of $t$ multiplying $e^{-1/(2r)-\alpha t^2}$, with additive
error $o(1)$ for each fixed $t$. The conclusion then concerns
$K_r(L)/(b c_r A_r(n))$. We will use this with $b$ as small as one.
\end{remark}

\section{Group tables}\label{sec:groups}

\begin{proof}[Proof of \cref{thm:group}]
Summing the equality $\bar x+\bar y=\ov{xy}$ on an $r$-plex gives
$2rs_G=rs_G$, which proves the obstruction.

Assume $rs_G=0$. The error $o(n)$ in the unnormalized stationary
sum need not be $o(q)$. To retain relative precision we use the
full-size localization in~\cite[Section~4]{Plexes}. Here are the
inputs and the dependence on parity in that argument.

Let $T$ be any of the arrays $T_t$ on the $N$ copies. It is
polystochastic, supported on the blocks of $G$ and at least $T_0/2$
there. For each of the $q$ characters $\chi$ of $G^{\ab}$ use the
triple
\[
 u_\chi=(\chi(\bar x),\chi(\bar y),\ov{\chi(\bar z)})
\]
on the corresponding copies. It has product one on every supported
triple, so it is stationary of value one. Distinct characters give
orthogonal functions in each part. By~\cite[Lemma~4.2]{Plexes} these
triples form a maximal separated family at the small cutoff of that
lemma. This assertion uses $2T-T_0\ge0$ and the group law, with no
condition on the parity of $r$.

By~\cite[Lemma~4.1]{Plexes}, $P(T)/B_N$ is the sum of the local
terms of this family up to $O(e^{-\gamma N})$ for an absolute
$\gamma>0$. The term at the constant triple is
$e^{-\kappa(T)/2}+O(N^{-1})$. To see why every term is equal to
this one, recall that each term pairs the projection of the $N$th
power of the trilinear form near the specified direction with the
monomial using all $3N$ coordinates once. The pairing is unitary
invariant, and the projection truncates the degree in the orthogonal
complement in each part. The diagonal unitary multiplying by $u_\chi$
sends the constant direction to that character direction, hence
intertwines the projections. It fixes the trilinear form by the
support condition. Its multiplier on the monomial is
\[
 \left(\prod_{g\in G}\chi(\bar g)\right)^r=\chi(rs_G)=1 .
\]
This is the only step in the calculation of~\cite[Section~4]{Plexes}
where evenness of $r$ was used. We have proved
\[
 \frac{P(T)}{qB_N}=e^{-\kappa(T)/2}
         +O(N^{-1})+O(e^{-\gamma N}/q).
\]
Average over pivots and use~\eqref{eq:collision} and the extraction
in \cref{sec:formula} with normalizer $q$. Since $q\ge1$ throughout,
this proves the required uniform asymptotic.
\end{proof}

Relabelling the three parts independently gives a bijection of
plexes. For every admissible $P$, the group in~\eqref{eq:admissible}
is abelian, so $q=n$. In particular
\begin{equation}\label{eq:attain}
                K_r(P)=(1+o(1))D_r(n).
\end{equation}

\section{Above one half}\label{sec:half}

We prove \cref{thm:stability}(a). Suppose that
$K_r(L)\ge(1/2+\delta)D_r(n)$. Fix $d>0$ with $16d\le\delta$ and
$d\le1/100$, put $J=1/d$ and take $0<\eps\le d/100$ small enough for
\cref{prop:powers} and the geometric estimates. Let
$\mathcal B=\{u\in\A_\eps(L):n(1-\lambda)\le J\}$. For large $n$,
\begin{equation}\label{eq:massinput}
 \begin{split}
 |\A_\eps(L)|&\le(1+d)n,\\
 \operatorname{Re}\sum_{\A_\eps(L)}W(u)^r&\ge(1/2+15d)n,\\
 \sum_{\A_\eps(L)\setminus\mathcal B}|W(u)|^r&\le 2dn .
 \end{split}
\end{equation}
The last bound uses $|W(u)|^r\le e^{-rn(1-\lambda)}$ and $e^{-J}\le d$.
In particular $|\mathcal B|\ge(1/2+13d)n$ and
$2|\mathcal B|>|\A_\eps(L)|$.

\subsection{The labels and their local law}

Here we use the following reconstruction from~\cite[Section~5,
Lemmas~5.1 and~5.2]{Maximum}. Its inputs are the size bounds on
$\mathcal B,\A_\eps$ above and the cutoff defining $\mathcal B$.
In that proof the count of transversals enters only to supply
these bounds. For example, write $t_b$ for the triple of phases of
$b\in\mathcal B$ and call a triple $w$ flat if every $|w_v|=1$.
A flat triple has bounded cost if
$n(1-\operatorname{Re}\Lambda(w))=O(1)$. For such $w$, rounding
$wt_b$ to the nearby stationary class gives an injection of
$\mathcal B$ into $\A_\eps$. Indeed, a collision would put two
distinct members of $\mathcal B$ at distance $O(n^{-1/2})$ in each
probability $L^2$ norm up to phases. The strict inequality $2|\mathcal B|>|\A_\eps|$ forces
the image to meet $\mathcal B$. Thus $w$ lies within $O(n^{-1/2})$
in each part of a quotient $t_c\ov{t_b}$ up to phases. This is the
majority step in the construction of the group.

There are an abelian group $G$ of order $Q$ and labels $a_v\in G$
on the letters such that the following hold for a constant $C$.
The character group $\widehat G$ indexes a subfamily
$\{u_\chi\}$ of $\A_\eps$ containing $\mathcal B$. We have
\begin{align}
 & Q\le n+C,\qquad
   |\{a_v:v\text{ in part }i\}|\ge n-C\quad(1\le i\le3),\label{eq:labels}\\
 & |\{e:\Delta_e\ne0\}|\le Cn,\qquad
         \Delta_e=\sum_{v\in e}a_v,\notag\\
 & \min_{|\gamma|=1}\sum_{v\text{ in part }i}
       |(u_\chi)_v-\gamma\chi(a_v)|^2\le C
       \quad(\chi\in\widehat G,\ 1\le i\le3).\notag
\end{align}
Write $a_*=\sum_v a_v$. For $0<\theta\le1/100$, let $E$ consist of
the letters incident with more than $\theta n$ nonzero defects.
Then $|E|\le3C/\theta$. Form a sum $Y$ of independent increments
in $G$.
\begin{itemize}
\item For every $v\in E$ choose one cell uniformly from the $n$
cells through $v$ and add its defect.
\item For each cell disjoint from $E$, add its defect with probability
$1/n$ and zero otherwise.
\end{itemize}
The choices for intersecting stars are independent. The local estimate
of~\cite[Lemma~6.1]{Maximum} applies by~\eqref{eq:labels} and
$\lambda(u_\chi)\ge3/4$. It gives, uniformly in $\chi$,
\[
 W(u_\chi)=\ov{\chi(a_*)}\,\E\chi(Y)+O_C(\theta)+O_{C,|E|}(n^{-1/2}).
\]
The independence of the first implied constant from $|E|$ permits
us to choose $\theta$ first and then take $n$ large, making the
total error at most $d/r$.

\subsection{Keeping the factor \texorpdfstring{$r$}{r}}

Both sides being compared are in the closed unit disk, where
$|z^r-w^r|\le r|z-w|$. Let $Y_1,\ldots,Y_r$ be independent copies
of $Y$. By character orthogonality,
\begin{align*}
 Q\Prob(Y_1+\cdots+Y_r=ra_*)
   &=\sum_{\chi\in\widehat G}\ov{\chi(ra_*)}\,(\E\chi(Y))^r\\
   &\ge\operatorname{Re}\sum_{\chi\in\widehat G}W(u_\chi)^r-dQ\\
   &\ge(1/2+11d)n .
\end{align*}
Here~\eqref{eq:massinput} bounds the cost of dropping the directions
outside the subfamily, and $Q\le(1+d)n$ for large $n$. Thus
\begin{equation}\label{eq:major}
              \Prob(Y_1+\cdots+Y_r=ra_*)\ge1/2+d .
\end{equation}

We recall a useful elementary observation from~\cite[Section~7]{Maximum}.
If the sum of independent variables has probability at least $1/2+d$
at $x$, each variable has a unique majority value of probability at
least $1/2+d$, and their majority values sum to $x$. To see this,
split the sum as $V+W$. Choose $a$ with $t=\Prob(W=x-a)\ge1/2+d$
by averaging. If $p=\Prob(V=a)$ then
\[
 1/2+d\le pt+(1-p)(1-t)=1/2+(2t-1)(p-1/2),
\]
since all other values of $V$ require a different value of $W$.
This gives $p\ge1/2+d$. Induct on the number of summands.

Apply the observation first to the $r$ copies and then to the
increments of a single copy. All copies have the same majority.
The trials on cells avoiding $E$ have majority zero. If $\mu_v$ is
the majority defect in the star of $v\in E$ and zero elsewhere, then
\begin{equation}\label{eq:balance}
 \Prob\left(Y=\sum_v\mu_v\right)\ge1/2+d,\qquad
             r\sum_v(a_v-\mu_v)=0 .
\end{equation}
In particular the majority need not be $a_*$. Cancelling $r$ in
the group would lose the even-degree case.

\subsection{No missing labels}

Put $b_v=a_v-\mu_v$ and $D_e=\sum_{v\in e}b_v$. At an exceptional
letter at most $(1/2-d)n+|E|$ incident cells have $D_e\ne0$.
Indeed a cell meeting no other exceptional letter has
$D_e=\Delta_e-\mu_v$. At all other letters the bound is $n/100+|E|$.
These estimates imply injectivity in each part. Suppose that two
letters in one part have the same new label. Index both stars by
the letters of the next part. In the third part retain one
nonexceptional representative of each label available there.
By~\eqref{eq:labels} this discards $O(1)$ letters. In each star,
fewer than $n/2$ cells have a nonzero new defect or a discarded
third letter. At a common remaining index the third labels agree
and hence the third letters agree. This contradicts the Latin property.

We explain why the missing-label estimate of~\cite[Sections~7.2
and~7.3]{Maximum} applies to the atom in~\eqref{eq:balance}, whose
location may have changed. If $Q>n$, choose a missing new label
$m_i$ in each part. Mark a cell $e$ in part $i$ if
$D_e=b_{e_i}-m_i$. This tests whether the other two labels sum to
$-m_i$, so there are between $2n-Q$ and $n$ marks of each type.
Discard marks on cells with two exceptional letters and on multiply
marked cells meeting $E$. There are only $O(1)$ of these. For two
specified marks and defect $g$ the three labels in the corresponding
order are $g+m_i,g+m_j,-g-m_i-m_j$, so fixing one exceptional letter
determines the cell.

Let $U_g,V_g$ count the remaining marks of defect $g$ on cells
avoiding and meeting $E$, respectively, divided by $n$. Every
mark has nonzero defect. For a fixed type and defect the letter
in that part is prescribed. The two star bounds therefore give
\[
 2.97\le\sum_g(U_g+V_g)\le3,\qquad
          U_g\le0.03,\qquad U_g+V_g\le1.5
\]
for large $n$. With $w_g=0.33U_g+V_g/2$, the independent increments
give
\[
 |\E\chi(Y)|\le e^{-X_\chi},\qquad
 X_\chi=\sum_g w_g(1-\operatorname{Re}\chi(g)).
\]
Indeed, for $m$ unit complex numbers $z_j$, Cauchy--Schwarz gives
\[
 \left|1+\frac1n\sum_{j=1}^m(z_j-1)\right|
 \le\exp\left(-\frac{1-m/n}{n}\sum_{j=1}^m
                                      (1-\operatorname{Re}z_j)\right).
\]
In each exceptional star translate by $-\mu_v$, leaving at most
$n/2$ nonzero increments. Each retained exceptional mark then occurs
alone on its cell. An ordinary trial has $m=1$ and can carry at
most three marks, so $0.33$ per mark suffices.

Put $R=\sum_g w_g$ and $V_0=\sum_g V_g$. Then
\[
 0.98+0.17V_0\le R\le1.5,\qquad
           \sum_g w_g^2\le0.01R+3V_0/8 ,
\]
using $0.33U_g\le0.01$ and $w_g\le3/4$. For a uniform character,
orthogonality and $w_0=0$ give $\E X_\chi=R$ and
$\E X_\chi^2\le R^2+\sum_g w_g^2$. The elementary inequality
$e^{-x}\le1-11x/16+3x^2/20$ for $x\ge0$
\cite[Section~7.3]{Maximum} gives, for every $y\in G$,
\begin{align*}
 \Prob(Y=y)&\le\E_\chi|\E\chi(Y)|\\
 &\le1-11R/16+3(R^2+0.01R+3V_0/8)/20\le1/2 .
\end{align*}
For the last inequality use $R^2\le2.48R-1.47$, the lower bound on
$R$ and $0\le V_0\le3$. This contradicts~\eqref{eq:balance}.

Thus $Q=n$. In particular the $b_v$ form three bijections onto $G$.
Writing $S=\sum_{g\in G}g$ we have $3rS=0$ by~\eqref{eq:balance}
and $2S=0$ by inversion. Hence $rS=0$. Define $P$ by
$-b_{P(x,y)}=b_x+b_y$. This table is admissible and agrees with $L$
away from the $O(n)$ original defects and the cells through $E$.
This proves part~(a) of \cref{thm:stability}.

\section{How many cells can change?}\label{sec:distance}

\subsection{One and two prescribed cells}

Write $K_r(L;x_1,\ldots,x_j)$ for the number of $r$-plexes
containing distinct positions $x_1,\ldots,x_j$.
For $j=1,2$ we have, uniformly,
\begin{equation}\label{eq:fixed}
 K_r(L;x_1,\ldots,x_j)=O_r(D_r(n)/n^j).
\end{equation}
To see this for $j=2$, return to the flat array $T_0$ of
\cref{sec:formula}. Above each prescribed position we can choose
a triple in $r^3$ ways. For any two choices the sum of weights of
perfect matchings containing both is
$O(r^{-2}NB_N/N^2)$ by~\cite[Lemma~2.2]{Permanents}. The sum is
zero for incompatible choices. Each plex in question has $(r!)^{3n}$
lifts of weight $r^{-N}$, and $r^NB_N/(r!)^{3n}=A_r(n)$.
This proves the claim. Summing over the other position counts
every plex through a given position $N-1$ times, giving $j=1$.

\subsection{The cost of a change}

Consider two squares $L,P$ and the set of $d$ positions where they
differ. For $X=L,P$, let $H_X,U_X,V_X$ be the sums of
$\ind_{\{m>0\}},m,m(m-1)$, respectively, over the $r$-plexes of
$X$, where $m$ counts the changed positions used by a plex.
The plexes avoiding all changes are the same in both squares.
Therefore
\[
 K_r(L)-K_r(P)=H_L-H_P,\qquad 0\le U_X-H_X\le V_X .
\]
By~\eqref{eq:fixed}, $U_X=O_r((d/n)D_r(n))$ and
$V_X=O_r((d/n)^2D_r(n))$. In particular
\begin{equation}\label{eq:edits}
 |K_r(L)-K_r(P)|=O_r((d/n)D_r(n)).
\end{equation}

Suppose now that $P$ is admissible. Its translations act transitively
on the positions, so $U_P=(rd/n)K_r(P)$ by counting incidences.
For any $r$-plex of $L$, the defects $a(i)+b(j)-c(L(i,j))$ sum to
zero by~\eqref{eq:admissible}. A defect is nonzero precisely at a
changed position, so $m=1$ is impossible. Hence $H_L\le V_L$ and
\[
 0\le K_r(L)-(1-rd/n)K_r(P)\le V_L+V_P .
\]
Since $K_r(P)\sim D_r(n)$ by \cref{thm:group}, this proves the
estimate~\eqref{eq:cost}, including the strict loss asserted there.

\subsection{Approaching the full bound}

Suppose $K_r(L)/D_r(n)\to1$. Fix a sufficiently small $\kappa>0$
and take $0<\eps\le\kappa/10^4$ small enough for \cref{prop:powers}.
Since $|W(u)|^r\le\lambda^n$, for large $n$ we have
\[
 \sum_{\A_\eps(L)}\lambda^n\ge(1-\kappa/50)n .
\]
There are at most $(1+16\eps)n$ terms, and each with
$n(1-\lambda)>\kappa$ is at most $1-\kappa/2$. Consequently at
least $0.9n$ classes satisfy $n(1-\lambda)\le\kappa$.

For clarity we recall how the reconstruction
of~\cite[Section~4]{Maximum} uses just this last conclusion.
Write $(f_i,g_i,\ov{h_i})$ for the phases of the $J\ge0.9n$
retained triples, using phase one at a zero.
Their column vectors satisfy
$\sum_i|g_i(y)-g_i(z)|^2\ge J$ for $y\ne z$, by the overlap estimate
at threshold $\kappa/n$ and~\eqref{eq:moduli}. Indeed their unnormalized
pairwise inner products on columns are at most $36\kappa$ in modulus.
Thus $\sum_z|\sum_i\ov{g_i(y)}g_i(z)|^2\le nJ+36\kappa J^2$,
of which the term $z=y$ uses $J^2$.

Let $U_x(y)=L(x,y)$ and choose a row $x_0$ minimizing
$E_x=\sum_{i,y}|h_i(U_x(y))-f_i(x)g_i(y)|^2$.
The phase estimate in~\cite[Section~4]{Maximum} gives
$\sum_x E_x\le120\kappa Jn$. With $R_x=U_{x_0}^{-1}U_x$ and
$d_x=16(E_x+E_{x_0})/J$, comparison of the two ways of multiplying
by $\ov{f_i(x_0)}f_i(x)$ and $\ov{f_i(x_0)}f_i(z)$ gives
\[
 \#\{y:R_xR_zy\ne R_zR_xy\}\le d_x+d_z,\qquad
                   \sum_xd_x\le3840\kappa n .
\]
Indeed the error in using the first multiplier has squared sum at most
$2(E_x+E_{x_0})$. The two paths give four errors and separation costs
at least $J$ at each disagreement.

The rows with $d_x\le1/4$ number at least $3n/4$, and their
permutations commute by integrality. The group they generate acts
transitively, since the images of any two columns under these rows
intersect. Hence it is regular. Let $b(x,y)$ count the rows $z$
witnessing disagreement at $y$, and take a column $y_0$ minimizing
$\sum_x b(x,y_0)$. For every $x$ use the group element $T_x$
taking $y_0$ to $R_x y_0$. These run through the group once.
If $R_xy\ne T_xy$, then $b(x,y)+b(x,y_0)\ge n/2$. Indeed the images
of $y$ and $y_0$ under the commuting rows that also commute with
$R_x$ at the respective columns must be disjoint, since a common
image would force equality. Summation gives
\[
 P(x,y)=U_{x_0}(T_xy),\qquad
 d(L,P)\le\frac4n\sum_{x,y} b(x,y)\le30720\kappa n .
\]
This square is an abelian table up to relabelling. Taking $\kappa$
arbitrarily small shows that the distance to a closest such table
is $o(n)$. By~\eqref{eq:edits} that table has a plex for all
sufficiently large $n$, hence is admissible. The reverse implication
follows from~\eqref{eq:edits} and \cref{thm:group}. This proves
\cref{thm:stability}(b).

\section{The maximum}\label{sec:maximum}

In an abelian group of order $n$ only the elements of order dividing
two contribute to the sum of all elements. They form a vector space
over the field of order two. Its elements sum to zero unless its
dimension is one. When $n\equiv2\pmod4$, every abelian group of order
$n$ has just one involution. At odd orders the cyclic group has none,
and when $4\mid n$ the group
$\mathbb Z/(n/2)\mathbb Z\times\mathbb Z/2\mathbb Z$ has three.
This gives an admissible table precisely when $r$ is even or
$n\not\equiv2\pmod4$.

In these cases \cref{thm:group} gives a table with
$(1+o(1))D_r(n)$ plexes. The matching upper bound follows from
\cref{prop:powers} and $|\A_\eps|\le(1+16\eps)n$, by letting
$\eps$ tend to zero after $n$ tends to infinity. By
\cref{thm:stability}(b), any sequence of maximizers of increasing
orders in this range is within $o(n)$ cells of admissible tables.
The strict loss in~\eqref{eq:cost} makes the distance zero eventually.
This proves the classification, including \cref{thm:duplex}.

Suppose now that $r$ is odd and $n=2q$ with $q$ odd.
By \cref{thm:stability}(a), $M_r(n)/D_r(n)\le1/2+o(1)$.
For the lower bound we use the deterministic turn-squares
of~\cite[Section~8]{Maximum}. See also~\cite{MMW} for this family.
On $G=\mathbb Z/q\mathbb Z\times\mathbb Z/2\mathbb Z$, put $h=(0,1)$
and fix $S\subseteq\mathbb Z/q\mathbb Z$ of size $s$. Define
\[
 L_S((x,i),(y,j))=(x+y,i+j)+\ind_{\{y-x\in S\}}h .
\]
This square is Latin, since with either input known the output first
determines the missing residue and then the missing bit. The switch
is made $2s$ times in every row, column and symbol. For the last
assertion use $y-x=z-2x$ at first output $z$ and the oddness of $q$.

For $4s<n$, the $n$ character triples $(\chi,\chi,\ov\chi)$ thus
satisfy~\eqref{eq:stationary}, with value $1$ for $\chi(h)=1$ and
$1-4s/n$ for $\chi(h)=-1$. They represent distinct classes, half
of each sign. Their factors $Z$ are $\chi(h)$ since the elements
of $G$ sum to $h$. For $s=o(n)$ these classes all occur for each
fixed small $\eps$ and large $n$. At most $16\eps n$ others occur.
Taking powers in~\eqref{eq:powers} and then letting $\eps$ decrease
gives, for either parity of $r$,
\begin{equation}\label{eq:turn}
 \frac{K_r(L_S)}{D_r(n)}
      =\frac{1+(-1)^r(1-4s/n)^{rn}}2+o(1).
\end{equation}
Taking $s$ tending to infinity with $s=o(n)$ proves the desired
lower bound and completes the proof of \cref{thm:maximum}.
We leave the exact maximizers in this last case open.

\section{A square with few duplexes}\label{sec:rare}

Luria~\cite[Sections~2 and~3]{Luria} constructs Latin squares with few
transversals. We use his square and his congruence on the shifted
block. For a duplex the congruence allows an intermediate count in
that block. We handle it by changing the weights of all three
diagonal blocks together.

\begin{theorem}\label[theorem]{thm:rare}
Let $q\ge1$ be odd and $n=3q$. The Latin square $L$ on
$\mathbb Z/q\mathbb Z\times\mathbb Z/3\mathbb Z$ defined by
\[
 L((a,x),(b,y))=(a+b+\ind_{\{x=y=0\}},x+y)
\]
satisfies
\[
 0<K_2(L)\le A_2(n)\exp\left(-n\log(9/8)+41\sqrt n\log2\right).
\]
\end{theorem}

For one input and the output, the other input is determined by
solving for its second coordinate first. This proves the Latin
property. For each of $c=1,2$ the cells $a=b$, $y=x+c$ form a
transversal, since the symbols are $(2a,2x+c)$. Their union is a
duplex.

\subsection{The profile of a duplex}

Let $T$ be a duplex and put $H=\#\{e\in T:x=y\}$ and
$F=\#\{e\in T:x=y=0\}$. Summing first coordinates in the square
gives $q\mid F$, since twice the sum of all first coordinates on
any part is zero modulo $q$. The four lines through the origin in
$(\mathbb Z/3\mathbb Z)^2$ give the identity
\[
 \ind_{\{x=y\}}+\ind_{\{x=0\}}+\ind_{\{y=0\}}+\ind_{\{x+y=0\}}
           =1+3\ind_{\{x=y=0\}} .
\]
Each of the last three terms on the left sums to $2q$ over $T$.
Thus $H=3F$. In particular $H=0$ or $H\ge n$.

Give each cell weight $f=\alpha$ if $x=y$ and $\beta$ otherwise.
We use two choices,
\[
 (\alpha,\beta)=(1/2,5/4)\quad\text{for }H=0,\qquad
 (\alpha,\beta)=(3/2,3/4)\quad\text{for }H\ge n .
\]
For each choice the sum on a row is $n$. In the indicated case
the product over the duplex is at least $(9/8)^n$, since
$(5/4)^2>9/8$ and $(3/2)(3/4)=9/8$.

\subsection{A weighted count}

Put $m=2n$. Take two copies of each letter and write $b(i)$ for the
letter underlying a copy. Define $w(i,j,k)$ to be $f(b(i),b(j))$
when $L(b(i),b(j))=b(k)$, and zero otherwise. The simple lifts of
duplexes correspond to a set $\mathcal P$ of pairs of permutations
$p=(\sigma,\tau)$ on $m$ letters. At row $i$ the two values give
the column and the symbol. By the multiplicity calculation in
\cref{sec:formula}, $|\mathcal P|=2^{3n}K_2(L)$.
For \emph{each} system of weights we claim
\begin{equation}\label{eq:budget}
 \sum_{p\in\mathcal P}\prod_{i=1}^m w(i,\sigma(i),\tau(i))
        \le B,\qquad
 B=\prod_{s=1}^m \left(2m(s/m)^2+12\right).
\end{equation}

Independently give the rows uniform priorities $s_i\in\{1,\ldots,m\}$.
For fixed $p$ let
\[
 R_i=\sum_{j,k:\,s_j,s_k\le s_i} w(i,\sigma(j),\tau(k)).
\]
This is positive since it includes the choice made at $i$.
For fixed priorities,
\begin{equation}\label{eq:priority}
 \sum_{p\in\mathcal P}\prod_i \frac{w(i,\sigma(i),\tau(i))}{R_i}
       \le1 .
\end{equation}
Indeed process the rows in decreasing order of priority, breaking
ties arbitrarily. After each prefix of choices, all choices for
the next row $i$ admitting a completion use columns and symbols
absent from the prefix. Their total weight is at most $R_i$ for
every completion, since their owners have priorities at most $s_i$.
Replacing $R_i$ by this smaller common total only increases the
products. The resulting fractions at each step sum to one, proving
the bound.

For a fixed $p$, condition on $s_i=s$. For distinct $i,j,k$ the
summand indexed by $j,k$ survives with probability $(s/m)^2$.
The sum of all weights at $i$ is $4n=2m$. Terms with $j=i$ or
$k=i$ have total weight at most four for each equality, since
fixing a column or symbol leaves two possible copies of the other
letter. Terms with $j=k$ also have total weight at most four.
Indeed a positive term requires
\[
 L(b(i),b(\sigma(j)))=b(\tau(j))=L(b(j),b(\sigma(j))),
\]
so $b(i)=b(j)$. Thus $\E[R_i\mid s_i=s]\le2m(s/m)^2+12$.
Concavity of the logarithm gives $\E\log\prod_i R_i\le\log B$.
Convexity of the exponential then gives
$\E[(\prod_i R_i)^{-1}]\ge1/B$. Averaging~\eqref{eq:priority}
proves~\eqref{eq:budget}.

\subsection{The error term}

Summing the two bounds~\eqref{eq:budget} covers every lift with
weight at least $(9/8)^n$. Hence
\[
 K_2(L)2^{3n}(9/8)^n\le2B,\qquad
 B=(m!)^2(2/m)^m\prod_{i=1}^m(1+6m/i^2).
\]
Put $a=\lceil\sqrt{6m}\rceil$. For $u\ge0$,
$1+u^2\le(1+u^2/(1+2u))^4$, by expanding through the quadratic
term and using $4(1+2u)+6u^2\ge(1+2u)^2$. Apply this with $u=a/i$.
The product of corrections is at most the fourth power of
\[
 \prod_{i=1}^m\frac{(i+a)^2}{i(i+2a)}
       =\binom{2a}a\frac{\binom{m+a}a}{\binom{m+2a}a}
       \le 4^a .
\]
Now $(m!)^2(2/m)^m/2^{3n}=A_2(n)$ and
$1+8a\le41\sqrt n$. This proves \cref{thm:rare}.

\leansection
\section*{Use of artificial intelligence}

The author directed the project and selected the results.
Astra 6.3, used through Codex, developed the original arguments. It also
completed the proofs, found the finite weighted estimate, wrote the
manuscript and the Lean formalization, and checked references. Separate
sessions reviewed the arguments and the text and audited the formal
statements. Claude Opus 5.6 (Anthropic) was used for a last literature
search, a last check of the formal statements and small edits of the text.
No human expert has reviewed the proofs.

\end{document}